\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={Erdos--Turan Universality after One Shuffle},
  pdfauthor={Christopher D. Long},
  pdfsubject={Random permutations, riffle shuffles, shelf shuffles, and permutation order}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{inputtheorem}[theorem]{Input theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Pp}{\mathbb P}
\newcommand{\Ee}{\mathbb E}

\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\Kol}{\mathrm d_{\mathrm K}}
\newcommand{\cL}{\mathcal L}
\newcommand{\cO}{\mathcal O}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cQ}{\mathcal Q}

\newcommand{\cG}{\mathcal G}
\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}

\title{Erd\H{o}s--Tur\'an Universality after One Shuffle}
\author{Christopher D. Long}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Consider one shuffle of an $n$-card deck, and let $L_n(j)$ be the least
common multiple of its cycle lengths at most $j$. We prove a total-variation
bound $C\exp(-c\sqrt{\log m})$ between the law of $(L_n(j))_{m\le j\le n}$
and the corresponding law for a uniform permutation. In particular the
bound compares the exact integer orders at the same deck size, even after
one ordinary two-pile riffle. The criterion is exponential decay of the
deviations from the uniform cycle-index coefficients. It holds for
triangular arrays of biased riffle shuffles and standardized words whose
largest letter mass stays below one by a fixed amount, for the corresponding
major-index models, and for asymmetric shelf shuffles. Two or more shelves
permit every asymmetry, including the endpoints; with a single shelf we
assume a fixed positive distance from both endpoints.

The normalized cycle-count and log-order processes indexed by logarithmic
length converge jointly to $(W(t),\sqrt3\int_0^t u\,dW(u))$.
The integer coupling transfers the sharp Barbour--Tavar\'e normal bound
and Zacharovas's first exact-mean Edgeworth term, with leading Kolmogorov
constant $\sqrt3/(8\sqrt{2\pi})$ at scale $(\log n)^{-1/2}$.
For $L=\log n$, a deterministic sum over prime powers up to $L^2$ gives
the same Edgeworth error. The elementary center $L^2/2-L\log L+L$
preserves the first correction with remainder $o(L^{-1/2})$.
The prime-power ordinary-riffle endpoint and mean also follow from
Zacharovas's finite-field polynomial theorems. Our proof combines a long-cycle coupling
with divisibility of intermediate lengths and a harmonic factorial-moment
bound for the product--LCM discrepancy.
\end{abstract}



\tableofcontents

\section{Introduction}

All asymptotic statements are as $n\to\infty$.  We write $\Phi$ and $\varphi$ for the standard normal distribution function and density.  For a permutation $\pi\in S_n$, its order is
\[
 \ord(\pi)=\lcm\{\text{cycle lengths of }\pi\}.
\]
Erd\H{o}s and Tur\'an proved that for a uniform random permutation
$\Pi_n$,
\[
 \frac{\log\ord(\Pi_n)-\frac12(\log n)^2}
 {\sqrt{\frac13(\log n)^3}}
 \Rightarrow N(0,1)
 \qquad\text{\cite{ErdosTuran1967}.}
\]
Barbour and Tavar\'e proved the sharp quantitative form: with
$\ell_n=\log n$,
\[
 \Kol\!\left(
 \frac{\log\ord(\Pi_n)-\frac12\ell_n^2
       +\ell_n\log\ell_n}
      {\sqrt{\ell_n^3/3}},
 N(0,1)
 \right)
 =O(\ell_n^{-1/2});
\]
see \cite{BarbourTavare1994} and the explicit formulation recorded in
\cite{Zacharovas2009}.  Zacharovas subsequently proved the first uniform
Edgeworth expansion, centered by the exact mean, with correction
\[
 \frac{\sqrt3}{8\sqrt{\log n}}(1-x^2)\varphi(x)
\]
and remainder $O(((\log\log n)/(\log n))^{2/3})$; in particular, the
$(\log n)^{-1/2}$ rate is optimal.  The subject was placed in the
probabilistic theory of logarithmic combinatorial structures; see, among
others, \cite{ArratiaTavare1992,ABT2003}.  The classical proof reflects two
facts.  First, cycle counts on logarithmic scales behave like independent
Poisson variables of means $1/r$.  Second, the logarithm of the product of
the cycle lengths can be replaced by the logarithm of their least common
multiple.

The present paper shows that this mechanism can be present long before the
underlying permutation is globally mixed.  Our most concrete result is the
following.

\begin{theorem}[One ordinary $2$-riffle shuffle]\label{thm:headline}
Let $\rho_n$ be the permutation obtained from the identity by one ordinary
Gilbert--Shannon--Reeds $2$-riffle shuffle.  Put
\[
 \ell_n=\log n,\qquad
 Y_n=\log\ord(\rho_n),\qquad
 m_n=\Ee Y_n,\qquad
 s_n=\sqrt{\ell_n^3/3}.
\]
For a uniform $\Pi_n\in S_n$, the integer orders satisfy
\[
 d_{\TV}\big(\cL(\ord(\rho_n)),\cL(\ord(\Pi_n))\big)
 \le C\exp(-c\sqrt{\log n}).
\]
The bivariate functional theorem in
Theorem~\ref{thm:general-functional} holds, and
\[
 \Kol\!\left(
 \frac{Y_n-\frac12\ell_n^2+\ell_n\log\ell_n}{s_n},
 N(0,1)
 \right)
 \le \frac{C}{\sqrt{\ell_n}}.
\]
Moreover,
\[
 \sup_{x\in\R}\left|
 \Pp\left\{\frac{Y_n-m_n}{s_n}\le x\right\}
 -\Phi(x)
 -\frac{\sqrt3}{8\sqrt{\ell_n}}(1-x^2)\varphi(x)
 \right|
 \le
 C\left(\frac{\log\ell_n}{\ell_n}\right)^{2/3},
\]
and therefore
\[
 \Kol\!\left(\frac{Y_n-m_n}{s_n},N(0,1)\right)
 =\frac{\sqrt3}{8\sqrt{2\pi\ell_n}}
 +O\!\left(\left(\frac{\log\ell_n}{\ell_n}\right)^{2/3}\right).
\]
Thus the normal-approximation rate is optimal.  Nevertheless,
\[
 d_{\TV}\bigl(\cL(\rho_n),\operatorname{Unif}(S_n)\bigr)\longrightarrow1.
\]
\end{theorem}

The TV statement is the specialization of Theorem~\ref{thm:integer-order} to $m=n$.
Thus the order statistic has already reached its uniform-permutation
universality class after one minimally nontrivial riffle shuffle, even
though the permutation itself remains asymptotically maximally far from
uniform.

The proof is organized around a cycle-index criterion that applies to two
different mechanisms. Theorem~\ref{thm:integer-order} bounds total
variation for the exact integer order and its entire truncated path,
before taking logarithms or a normal limit.

\begin{enumerate}[label=\textnormal{(\roman*)},leftmargin=2.2em]
\item For standardized permutations, Guerder's primitive-word theorem
gives an exact geometric-size decomposition of the cycle types
\cite{Guerder2026}.  It yields a cycle index whose non-Ewens coefficients
decay exponentially whenever the largest letter probability is bounded
away from one.

\item For asymmetric shelf shuffles, Tripathi's exact cycle-index formula
has the same analytic form \cite{Tripathi2026}.  The unique nondecaying
coefficient is precisely the uniform-permutation coefficient; every other
coefficient decays exponentially when there are at least two shelves or the asymmetry parameter stays away
from zero and one.
\end{enumerate}

The common probabilistic theorem is stronger than an endpoint central
limit theorem.  Put
\[
 K_n(t)=\sum_{r\le n^t}C_{n,r},
 \qquad
 \cO_n(t)=\log\lcm\{r\le n^t:C_{n,r}>0\},
 \qquad 0\le t\le1.
\]
We prove
\[
 \left(
 \frac{K_n(t)-t\log n}{\sqrt{\log n}},
 \frac{\cO_n(t)-\frac12t^2(\log n)^2}
      {\sqrt{\frac13(\log n)^3}}
 \right)
 \Rightarrow
 \left(
 W(t),\sqrt3\int_0^t u\,\dd W(u)
 \right).
\]
The two coordinates are driven by the same Brownian noise on logarithmic
cycle scale.  At the endpoint this gives
\[
 \left(
 \frac{K_n-\log n}{\sqrt{\log n}},
 \frac{\log\ord(\pi_n)-\frac12(\log n)^2}
      {\sqrt{\frac13(\log n)^3}}
 \right)
 \Rightarrow
 N\!\left(
 0,
 \begin{pmatrix}
 1&\sqrt3/2\\
 \sqrt3/2&1
 \end{pmatrix}
 \right).
\]

A further contribution is an abstract arithmetic transfer theorem.
For arbitrary component multiplicities $(C_r)$, let
\[
 B=\sum_r C_r\log r,
 \qquad
 L=\lcm\{r:C_r>0\}.
\]
Writing $D_m=\sum_{m\mid r}C_r$, the exact identity
\[
 B-\log L=\sum_m\Lambda(m)(D_m-1)_+
\]
reduces the product--LCM discrepancy to repeated prime-power divisibility.
We show that the bounds
\[
 \Ee C_r\ll\frac1r,
 \qquad
 \Ee\!\left[C_r(C_s-\one_{\{r=s\}})\right]\ll\frac1{rs}
\]
already imply
\[
 \Ee(B-\log L)=O(\log n\log\log n).
\]
The same estimate transfers the entire process, because the truncated
product--LCM discrepancy is nondecreasing in the truncation parameter.

\subsection*{Main applications}

The standardized-permutation, sharp Berry--Esseen, and Edgeworth theorems allow an arbitrary triangular array
of discrete distributions $p^{(n)}$ on finite or countable ordered
alphabets, subject only to
\[
 \sup_n\|p^{(n)}\|_\infty<1.
\]
No limiting alphabet distribution is assumed.  It contains:

\begin{itemize}[leftmargin=2em]
\item one biased riffle shuffle with arbitrary pile probabilities satisfying
the same nonconcentration condition;
\item one ordinary $a_n$-riffle shuffle for every sequence $a_n\ge2$;
\item major-index-biased permutations with every fixed parameter
$q\in(0,1)$, and uniformly for $q_n\ge q_0>0$.
\end{itemize}

The shelf-shuffle theorem permits arbitrary shelf numbers $m_n\ge1$ and
parameters
\[
 \eps\le p_n\le1-\eps.
\]
For $m_n\ge2$ the entire closed interval $0\le p_n\le1$ is allowed.

\subsection*{Relation with earlier work}

The cycle theory of riffle shuffles goes back to
Diaconis--McGrath--Pitman \cite{DiaconisMcGrathPitman1995}, and generalized
riffle distributions were developed by Stanley \cite{Stanley2001}.
Fulman obtained the biased riffle cycle index \cite{Fulman1998}.
Guerder recently gave a common primitive-word theory for standardized
permutations, including riffle and major-index models
\cite{Guerder2026}, proving in particular the endpoint cycle-count central
limit theorem and the macroscopic Poisson--Dirichlet limit. The exact
order coupling, the joint order path and the transfer of the uniform
Edgeworth term address different statistics. The symmetric shelf shuffle was analyzed by
Diaconis--Fulman--Holmes \cite{DiaconisFulmanHolmes2013}; Tripathi extended
its cycle index to the asymmetric model \cite{Tripathi2026}.  Tripathi also derives fixed-cycle limits and a macroscopic
Poisson--Dirichlet limit. We use the enumerative inputs to treat the
joint truncated-count and order processes.

For an ordinary $a$-riffle, the counts of primitive necklaces of length
$i$ give the multiset cycle index of \cite{DiaconisMcGrathPitman1995}.
For every integer $a\ge2$, Arratia, Barbour and Tavar\'e already compared
the long components of this multiset with uniform long cycles in total
variation and proved a functional Brownian limit for the count process
\cite{ABT1993}. When $a$ is a prime power the necklace counts are exactly
the counts of monic irreducibles in $\mathbb F_a[x]$. Unique factorization
then identifies the riffle order with the splitting-field degree of a
uniform monic degree-$n$ polynomial: in either model it is the LCM of
the occupied degrees. Thus Zacharovas's polynomial Theorems~5 and~6 in
\cite{Zacharovas2009} already give the endpoint Edgeworth formula and
the asymptotic mean for fixed prime-power riffles, including $a=2$. Our transfer applies to
general triangular families, including biased riffles and asymmetric shelves.

The weighted additive-to-LCM argument was motivated by the comparable-rate
Luce order problem.  No theorem from the Luce papers is used here.

\section{Weighted additive-to-LCM transfer}

We begin with the model-independent arithmetic step.

Let $(C_r)_{1\le r\le U}$ be arbitrary nonnegative integer-valued random
variables.  Define
\[
 B(U)=\sum_{r\le U}C_r\log r,
 \qquad
 L(U)=\lcm\{r\le U:C_r>0\},
\]
with $\lcm\varnothing=1$, and
\[
 D_m(U)=\sum_{\substack{r\le U\\m\mid r}}C_r.
\]

\begin{theorem}[Exact weighted transfer]\label{thm:abstract-transfer}
For every $1\le y\le U$,
\[
 B(U)-\log L(U)
 =
 \sum_{m\le U}\Lambda(m)\bigl(D_m(U)-1\bigr)_+,
\]
and
\begin{align}
 \Ee[B(U)-\log L(U)]
 \le{}&
 \sum_{m\le y}\Lambda(m)\Ee D_m(U)
 \notag\\
 &+\frac12\sum_{y<m\le U}\Lambda(m)\Ee(D_m(U))_2.
 \label{eq:abstract-transfer}
\end{align}
\end{theorem}

\begin{proof}
The identities
\[
 \log r=\sum_{m\mid r}\Lambda(m)
\]
and
\[
 \log L(U)=\sum_{m\le U}\Lambda(m)\one_{\{D_m(U)\ge1\}}
\]
give
\[
 B(U)-\log L(U)
 =
 \sum_{m\le U}\Lambda(m)
 \left(D_m(U)-\one_{\{D_m(U)\ge1\}}\right).
\]
The summand in parentheses equals $(D_m(U)-1)_+$.  For every nonnegative
integer $D$,
\[
 (D-1)_+\le D,
 \qquad
 (D-1)_+\le\frac12(D)_2.
\]
Use the first inequality for $m\le y$ and the second for $m>y$.
\end{proof}

\begin{corollary}[Harmonic moment criterion]\label{cor:harmonic-transfer}
Suppose that
\[
 \Ee C_r\le\frac{A}{r}
\]
and
\[
 \Ee\!\left[C_r(C_s-\one_{\{r=s\}})\right]\le\frac{B}{rs}
\]
for all $r,s\le U$.  Then
\[
 \Ee[B(U)-\log L(U)]
 \le
 C\left\{
 A\log(eU)\log(ey)
 +B\frac{\log^2(eU)}{y}
 \right\}.
\]
In particular, with $y=\log^2(eU)$,
\[
 \Ee[B(U)-\log L(U)]
 =
 O\!\left(A\log U\log\log U+B\right).
\]
\end{corollary}

\begin{proof}
The first-moment assumption gives
\[
 \Ee D_m(U)
 \le\frac{A}{m}\sum_{j\le U/m}\frac1j
 \le\frac{A}{m}\log\frac{eU}{m}.
\]
Also,
\[
 (D_m(U))_2
 =
 \sum_{\substack{r,s\le U\\m\mid r,\ m\mid s}}
 C_r(C_s-\one_{\{r=s\}}),
\]
so
\[
 \Ee(D_m(U))_2
 \le
 \frac{B}{m^2}
 \left(\sum_{j\le U/m}\frac1j\right)^2
 \le
 \frac{B}{m^2}\log^2\frac{eU}{m}.
\]
Chebyshev's estimate $\sum_{m\le x}\Lambda(m)=O(x)$ and partial summation
give
\[
 \sum_{m\le y}\frac{\Lambda(m)}m=O(\log(ey)),
 \qquad
 \sum_{m>y}\frac{\Lambda(m)}{m^2}=O(1/y).
\]
Substitution in \eqref{eq:abstract-transfer} proves the result.
\end{proof}

For a process version, put
\[
 B_n(t)=\sum_{r\le n^t}C_{n,r}\log r,
 \qquad
 L_n(t)=\lcm\{r\le n^t:C_{n,r}>0\}.
\]

\begin{lemma}[Functional transfer]\label{lem:functional-transfer}
The function
\[
 t\longmapsto B_n(t)-\log L_n(t)
\]
is nonnegative and nondecreasing.  Consequently,
\[
 \sup_{0\le t\le1}
 \bigl|B_n(t)-\log L_n(t)\bigr|
 =
 B_n(1)-\log L_n(1).
\]
Thus, if $s_n>0$ and
\[
 \frac{B_n(1)-\log L_n(1)}{s_n}\longrightarrow0
\]
in probability, then the additive and LCM processes differ by
$o_{\Pp}(1)$ uniformly after division by $s_n$.
\end{lemma}

\begin{proof}
When the threshold crosses a length $r$ with $C_{n,r}>0$, the additive
statistic increases by $C_{n,r}\log r$, while the logarithm of the least
common multiple increases by at most $\log r$.  Hence the discrepancy
cannot decrease.
\end{proof}

\section{Exponentially Ewens-stable cycle indices}

We now isolate the probabilistic condition common to standardized
permutations and shelf shuffles.

For a permutation $\pi$, write $C_r(\pi)$ for its number of $r$-cycles.

\begin{definition}[Triangular cycle-index family]\label{def:triangular}
For each target size $n$, let
\[
 \{\Pp_{n,m}:m\ge0\}
\]
be probability measures on $S_m$, with the convention that $S_0$ contains
the empty permutation.  Their cycle index is
\[
 \cZ_n(u,\mathbf x)
 =
 1+\sum_{m\ge1}u^m
 \Ee_{n,m}\prod_{r\ge1}x_r^{C_r}.
\]
We study the diagonal random permutation
\[
 \pi_n\sim\Pp_{n,n}.
\]
\end{definition}

\begin{definition}[Exponential Ewens stability]\label{def:stability}
The triangular family is \emph{exponentially Ewens-stable} if there are
real coefficients $b_{n;r,k}$ and constants $A<\infty$, $\rho\in(0,1)$,
independent of $n$, such that
\begin{equation}\label{eq:cycle-index-form}
 \cZ_n(u,\mathbf x)
 =
 \exp\left\{
 \sum_{r\ge1}\sum_{k\ge1}
 \frac{b_{n;r,k}}{rk}x_r^k u^{rk}
 \right\}
\end{equation}
as a formal power series, and
\begin{align}
 |b_{n;r,1}-1|&\le A\rho^r,
 \label{eq:stability-one}\\
 |b_{n;r,k}|&\le A\rho^{rk},
 \qquad k\ge2.
 \label{eq:stability-high}
\end{align}
The normalization $\cZ_n(u,\mathbf1)=(1-u)^{-1}$ is included in the
definition, since every coefficient at $\mathbf x=\mathbf1$ is one.
\end{definition}

The coefficient $b_{n;r,1}=1$ is the uniform-permutation contribution.
The remaining terms are allowed to depend arbitrarily on $n$, but must be
exponentially confined to short cycle lengths.

Put
\[
 \ell_n=\log n,
 \qquad
 u_{n,r}=\frac{\log r}{\ell_n}.
\]
For a bounded function $f:[0,1]\to\R$, define the logarithmic cycle field
\[
 \cG_n(f)
 =
 \frac1{\sqrt{\ell_n}}
 \sum_{r=1}^n
 f(u_{n,r})\left(C_{n,r}-\frac1r\right).
\]

\begin{theorem}[Gaussian logarithmic cycle field]\label{thm:cycle-field}
Let $(\pi_n)$ be an exponentially Ewens-stable triangular family.  For
every fixed collection of bounded Riemann-integrable functions
$f_1,\ldots,f_d$ on $[0,1]$,
\[
 \bigl(\cG_n(f_1),\ldots,\cG_n(f_d)\bigr)
 \Rightarrow
 \left(
 \int_0^1f_1(u)\,\dd W(u),\ldots,
 \int_0^1f_d(u)\,\dd W(u)
 \right).
\]
Equivalently, the limit is centered Gaussian with covariance
\[
 \Cov(\cG(f),\cG(g))=\int_0^1f(u)g(u)\,\dd u.
\]
\end{theorem}

The main process consequence is the following.

\begin{theorem}[Functional Erd\H{o}s--Tur\'an universality]
\label{thm:general-functional}
Let $(\pi_n)$ be exponentially Ewens-stable, and let $C_{n,r}=C_r(\pi_n)$.
Set
\[
 K_n(t)=\sum_{r\le n^t}C_{n,r},
\]
and
\[
 \cO_n(t)=\log\lcm\{r\le n^t:C_{n,r}>0\}.
\]
Then, in $D([0,1],\R^2)$,
\begin{equation}\label{eq:functional-main}
 \left(
 \frac{K_n(t)-t\ell_n}{\sqrt{\ell_n}},
 \frac{\cO_n(t)-\frac12t^2\ell_n^2}
      {\sqrt{\ell_n^3/3}}
 \right)_{0\le t\le1}
 \Rightarrow
 \left(
 W(t),\sqrt3\int_0^t u\,\dd W(u)
 \right)_{0\le t\le1}.
\end{equation}
The limiting process is continuous and has covariance kernels
\begin{align*}
 \Cov(W(s),W(t))&=\min(s,t),\\
 \Cov\left(
 \sqrt3\int_0^s u\,\dd W(u),
 \sqrt3\int_0^t u\,\dd W(u)
 \right)&=\min(s,t)^3,\\
 \Cov\left(
 W(s),\sqrt3\int_0^t u\,\dd W(u)
 \right)&=\frac{\sqrt3}{2}\min(s,t)^2.
\end{align*}
\end{theorem}

\begin{corollary}[Endpoint joint law]\label{cor:endpoint-joint}
Under the hypotheses of Theorem~\ref{thm:general-functional},
\[
 \left(
 \frac{K_n-\log n}{\sqrt{\log n}},
 \frac{\log\ord(\pi_n)-\frac12(\log n)^2}
      {\sqrt{\frac13(\log n)^3}}
 \right)
 \Rightarrow
 N\!\left(
 0,
 \begin{pmatrix}
 1&\sqrt3/2\\
 \sqrt3/2&1
 \end{pmatrix}
 \right).
\]
In particular,
\[
 \frac{\log\ord(\pi_n)-\frac12(\log n)^2}
 {\sqrt{\frac13(\log n)^3}}
 \Rightarrow N(0,1).
\]
\end{corollary}

\begin{theorem}[Sharp Berry--Esseen universality]
\label{thm:sharp-be}
Let $(\pi_n)$ be an exponentially Ewens-stable triangular family with
stability constants $A$ and $\rho$.  Put
\[
 \ell_n=\log n,
 \qquad
 a_n=\frac12\ell_n^2-\ell_n\log\ell_n,
 \qquad
 s_n=\sqrt{\ell_n^3/3}.
\]
Then there is $C=C(A,\rho)<\infty$ such that, for all $n\ge3$,
\begin{equation}\label{eq:sharp-be}
 \Kol\!\left(
 \frac{\log\ord(\pi_n)-a_n}{s_n},N(0,1)
 \right)
 \le \frac{C}{\sqrt{\ell_n}}.
\end{equation}
The estimate is uniform over every triangular subfamily with common
stability constants.
\end{theorem}

\begin{theorem}[Universal first Edgeworth expansion and optimality]
\label{thm:edgeworth}
Let $(\pi_n)$ be an exponentially Ewens-stable triangular family with
common stability constants $A$ and $\rho$.  Put
\[
 Y_n=\log\ord(\pi_n),\qquad
 m_n=\Ee Y_n,\qquad
 \ell_n=\log n,\qquad
 s_n=\sqrt{\ell_n^3/3}.
\]
Then there is $C=C(A,\rho)<\infty$ such that, for all sufficiently large
$n$,
\begin{equation}\label{eq:edgeworth}
 \sup_{x\in\R}\left|
 \Pp\left\{\frac{Y_n-m_n}{s_n}\le x\right\}
 -\Phi(x)
 -\frac{\sqrt3}{8\sqrt{\ell_n}}(1-x^2)\varphi(x)
 \right|
 \le
 C\left(\frac{\log\ell_n}{\ell_n}\right)^{2/3}.
\end{equation}
Consequently,
\begin{equation}\label{eq:kol-exact}
 \Kol\!\left(\frac{Y_n-m_n}{s_n},N(0,1)\right)
 =
 \frac{\sqrt3}{8\sqrt{2\pi\ell_n}}
 +O_{A,\rho}\!\left(
 \left(\frac{\log\ell_n}{\ell_n}\right)^{2/3}
 \right).
\end{equation}
In particular, the $(\log n)^{-1/2}$ convergence rate is optimal.  Both
statements are uniform over every triangular subfamily with the same
stability constants.
\end{theorem}

\begin{corollary}[Deterministic centers for the first Edgeworth term]
\label{cor:det-centers}
Under the assumptions of Theorem~\ref{thm:edgeworth}, write $L=\log n$,
$s=\sqrt{L^3/3}$, $G(v)=v-1+e^{-v}$, and let $\Lambda$ be the von Mangoldt
function. Set
\[
 b(L)=\tfrac12 L^2-\sum_{2\le m\le n}\Lambda(m)G(L/m),\qquad
 c(L)=\tfrac12 L^2-L\log L+L .
\]
Uniformly for common stability constants, $\Ee Y_n=b(L)+O_{A,\rho}((\log L)^2)$.
Both \eqref{eq:edgeworth} and \eqref{eq:kol-exact} hold with $b(L)$ in
place of $m_n$ and their stated error. They also hold with the sum defining
$b(L)$ truncated at $\min(n,\lfloor L^2\rfloor)$. With the elementary
center $c(L)$ the expansion takes the unconditional form
\[
 \sup_x\left|\Pp\{(Y_n-c(L))/s\le x\}-\Phi(x)
  -\frac{\sqrt3}{8\sqrt L}(1-x^2)\varphi(x)\right|
 =o_{A,\rho}(L^{-1/2}).
\]
\end{corollary}

The qualitative and quantitative proofs occupy the next sections.

\section{Cumulants from the cycle index}

Fix cutoffs
\[
 b_n=\lceil(\log n)^3\rceil,
 \qquad
 U_n=\left\lfloor\frac{n}{(\log n)^3}\right\rfloor.
\]
For bounded arrays $f_{n,r}^{(j)}$, supported on $b_n<r\le U_n$, put
\[
 S_{n,j}=\sum_{b_n<r\le U_n}f_{n,r}^{(j)}C_{n,r}.
\]

\begin{proposition}[Mixed-cumulant extraction]\label{prop:mixed-cumulant}
Fix $q\ge1$ and $M<\infty$.  There are constants
$C_{q,M}<\infty$ and $\rho_{q,M}\in(0,1)$, depending only on
$q,M,A,\rho$, such that, uniformly over arrays satisfying
\[
 |f_{n,r}^{(j)}|\le M,
 \qquad
 1\le j\le q,
\]
one has
\begin{equation}\label{eq:mixed-cumulant}
 \left|
 \kappa(S_{n,1},\ldots,S_{n,q})
 -
 \sum_{b_n<r\le U_n}
 \frac{\prod_{j=1}^q f_{n,r}^{(j)}}{r}
 \right|
 \le
 C_{q,M}(1+\log n)^q\rho_{q,M}^{\,b_n}.
\end{equation}
\end{proposition}

\begin{proof}
For $\mathbf z=(z_1,\ldots,z_q)$, substitute
\[
 x_r=\exp\left(\sum_{j=1}^qz_jf_{n,r}^{(j)}\right)
\]
for $b_n<r\le U_n$, and $x_r=1$ otherwise.  Since
$\cZ_n(u,\mathbf1)=(1-u)^{-1}$,
\[
 \Ee\exp\left(\sum_{j=1}^qz_jS_{n,j}\right)
 =
 [u^n]\frac1{1-u}\exp H_n(u,\mathbf z),
\]
where
\[
 H_n(u,\mathbf z)
 =
 \sum_{b_n<r\le U_n}\sum_{k\ge1}
 \frac{b_{n;r,k}}{rk}
 \left[
 \exp\left(k\sum_{j=1}^qz_jf_{n,r}^{(j)}\right)-1
 \right]u^{rk}.
\]

For a nonempty set $B\subseteq[q]$, define
\[
 H_{n,B}(u)
 =
 \left.
 \prod_{j\in B}\frac{\partial}{\partial z_j}
 H_n(u,\mathbf z)
 \right|_{\mathbf z=0}.
\]
Then
\[
 H_{n,B}(u)
 =
 \sum_{b_n<r\le U_n}
 \frac{\prod_{j\in B}f_{n,r}^{(j)}}r
 \left[
 b_{n;r,1}u^r+
 \sum_{k\ge2}b_{n;r,k}k^{|B|-1}u^{rk}
 \right].
\]
Write
\[
 H_{n,B}(u)=A_{n,B}(u)+E_{n,B}(u),
\]
where
\[
 A_{n,B}(u)
 =
 \sum_{b_n<r\le U_n}
 \frac{\prod_{j\in B}f_{n,r}^{(j)}}r u^r.
\]
By \eqref{eq:stability-one}--\eqref{eq:stability-high}, the coefficients
of $E_{n,B}$ have exponentially summable absolute values, and
\begin{equation}\label{eq:E-small-l1}
 \sum_{m\ge0}|[u^m]E_{n,B}(u)|
 \le C_{q,M}\rho_1^{b_n}
\end{equation}
for some $\rho_1\in(0,1)$.

The derivative
\[
 \left.
 \partial_{z_1}\cdots\partial_{z_q}
 e^{H_n(u,\mathbf z)}
 \right|_{\mathbf z=0}
\]
is the sum, over set partitions $\pi$ of $[q]$, of
\[
 \prod_{B\in\pi}H_{n,B}(u).
\]
The product of the $A_{n,B}$ terms has degree at most $qU_n<n$ for all
large $n$.  Therefore
\[
 [u^n]\frac1{1-u}\prod_{B\in\pi}A_{n,B}(u)
 =
 \prod_{B\in\pi}A_{n,B}(1).
\]
Every remaining product contains at least one $E_{n,B}$, and its total
absolute coefficient mass is
\[
 O_{q,M}\bigl((1+\log n)^q\rho_1^{b_n}\bigr)=o(1)
\]
by \eqref{eq:E-small-l1}.  It follows that all joint moments of order at
most $q$ differ by $o(1)$ from those of the formal random vector with
cumulant generating function $H_n(1,\mathbf z)$.

For each block of size $j\le q$, the preceding argument with $j$
derivatives bounds the actual and formal moments by $O_{q,M}((1+\log n)^j)$
and their difference by $O_{q,M}((1+\log n)^j\rho_1^{b_n})$.
In the moment--cumulant partition formula the block sizes sum to $q$.
Telescoping each product therefore bounds its difference by
$O_{q,M}((1+\log n)^q\rho_1^{b_n})$. In particular,
\[
 \kappa(S_{n,1},\ldots,S_{n,q})
 =
 \left.
 \partial_{z_1}\cdots\partial_{z_q}
 H_n(1,\mathbf z)
 \right|_{\mathbf z=0}
 +o(1).
\]
The derivative on the right is
\[
 \sum_{b_n<r\le U_n}
 \frac{\prod_jf_{n,r}^{(j)}}r
 \left[
 b_{n;r,1}
 +\sum_{k\ge2}b_{n;r,k}k^{q-1}
 \right].
\]
The difference from the main term in \eqref{eq:mixed-cumulant} is bounded
by $C_{q,M}\rho_1^{b_n}$, again using exponential stability.  Combining
the two bounds and enlarging the constants gives the displayed estimate.
\end{proof}

The same cycle index gives the moment estimates needed for the arithmetic
transfer.

\begin{proposition}[Harmonic one- and two-cycle bounds]
\label{prop:harmonic-moments}
There is a constant $C<\infty$, depending only on $A,\rho$, such that,
for all $n$ and all $r,s\le n$,
\[
 \Ee C_{n,r}\le\frac{C}{r},
\]
and
\[
 \Ee\!\left[
 C_{n,r}(C_{n,s}-\one_{\{r=s\}})
 \right]
 \le\frac{C}{rs}.
\]
\end{proposition}

\begin{proof}
Differentiate \eqref{eq:cycle-index-form} with respect to $x_r$ and set
$\mathbf x=\mathbf1$.  Since $\cZ_n(u,\mathbf1)=(1-u)^{-1}$,
\[
 \Ee C_{n,r}
 =
 [u^n]\frac1{1-u}
 \left(
 \frac1r\sum_{k\ge1}b_{n;r,k}u^{rk}
 \right).
\]
Thus
\[
 |\Ee C_{n,r}|
 \le\frac1r\sum_{k\ge1}|b_{n;r,k}|
 \le\frac{C}{r}.
\]

For $r\ne s$, two differentiations give
\[
 \Ee(C_{n,r}C_{n,s})
 =
 [u^n]\frac1{1-u}A_{n,r}(u)A_{n,s}(u),
\]
where
\[
 A_{n,r}(u)=\frac1r\sum_{k\ge1}b_{n;r,k}u^{rk}.
\]
The absolute coefficient mass of $A_{n,r}$ is at most $C/r$, proving the
claim.

For $r=s$,
\[
 \Ee(C_{n,r})_2
 =
 [u^n]\frac1{1-u}
 \left(A_{n,r}(u)^2+B_{n,r}(u)\right),
\]
where
\[
 B_{n,r}(u)
 =
 \frac1r\sum_{k\ge2}(k-1)b_{n;r,k}u^{rk}.
\]
The first term has absolute coefficient mass $O(r^{-2})$.  The second has
mass
\[
 O\left(\frac{\rho^{2r}}r\right)=O(r^{-2}),
\]
because $\sup_{r\ge1}r\rho^{2r}<\infty$.
\end{proof}

\section{Long-cycle coupling, sharp Berry--Esseen, and Edgeworth transfer}
\label{sec:be}

The exponential coefficient condition gives substantially more than fixed
cumulant control: after a growing short-cycle cutoff, the complete remaining
cycle vector is close in total variation to that of a uniform permutation.
This permits direct transfer of the sharp classical rate and of the first classical Edgeworth term.

Let $\Pi_n$ be uniform on $S_n$, and write $C^0_{n,r}=C_r(\Pi_n)$.
For an integer $b\ge1$, set
\[
 \mathbf C_n^{>b}=(C_{n,r})_{r>b},
 \qquad
 \mathbf C_n^{0,>b}=(C^0_{n,r})_{r>b}.
\]

\begin{proposition}[Exponential long-cycle total-variation universality]
\label{prop:long-cycle-tv}
For every exponentially Ewens-stable triangular family, there is
$C=C(A,\rho)<\infty$ such that, uniformly in $n$ and $b\ge1$,
\begin{equation}\label{eq:long-cycle-tv}
 d_{\TV}\!\left(
 \cL(\mathbf C_n^{>b}),
 \cL(\mathbf C_n^{0,>b})
 \right)
 \le C\rho^b.
\end{equation}
\end{proposition}

\begin{proof}
Let
\[
 d_{n;r,k}=b_{n;r,k}-\one_{\{k=1\}}.
\]
The uniform-permutation cycle index is
\[
 \cZ_0(u,\mathbf x)
 =\exp\left\{\sum_{r\ge1}\frac{x_ru^r}{r}\right\}.
\]
Since both cycle indices equal $(1-u)^{-1}$ at $\mathbf x=\mathbf1$,
\[
 \exp\left\{
 \sum_{r,k\ge1}\frac{d_{n;r,k}}{rk}u^{rk}
 \right\}=1.
\]
The exponent has zero constant term, so it vanishes as a formal power
series.  After setting $x_r=1$ for $r\le b$, we therefore have the exact
factorization
\begin{equation}\label{eq:long-index-factor}
 \cZ_n^{>b}(u,\mathbf x)
 =\cZ_0^{>b}(u,\mathbf x)\exp R_{n,b}(u,\mathbf x),
\end{equation}
where
\[
 R_{n,b}(u,\mathbf x)
 =\sum_{r>b}\sum_{k\ge1}
 \frac{d_{n;r,k}}{rk}(x_r^k-1)u^{rk}.
\]

For an absolutely summable multivariate series $F$, let $\|F\|_1$ denote
its total absolute coefficient mass.  Exponential stability gives
\begin{align*}
 \|R_{n,b}\|_1
 &\le
 2A\sum_{r>b}\frac{\rho^r}{r}
 +2A\sum_{r>b}\sum_{k\ge2}\frac{\rho^{rk}}{rk}
 \\
 &\le C\rho^b.
\end{align*}
The coefficient $\ell^1$ norm is submultiplicative, and hence
\begin{equation}\label{eq:exp-R-l1}
 \|e^{R_{n,b}}-1\|_1
 \le e^{\|R_{n,b}\|_1}-1
 \le C\rho^b.
\end{equation}

For each $m\ge0$, the coefficient polynomial
$[u^m]\cZ_0^{>b}$ has nonnegative coefficients whose sum is
\[
 [u^m]\cZ_0^{>b}(u,\mathbf1)
 =[u^m](1-u)^{-1}=1.
\]
Taking the coefficient of $u^n$ in
\eqref{eq:long-index-factor}, using convolution and
\eqref{eq:exp-R-l1}, gives
\[
 \sum_{\mathbf c}
 \left|
 \Pp\{\mathbf C_n^{>b}=\mathbf c\}
 -\Pp\{\mathbf C_n^{0,>b}=\mathbf c\}
 \right|
 \le C\rho^b.
\]
Division by two proves \eqref{eq:long-cycle-tv}.
\end{proof}

\begin{lemma}[Feller spacings]\label{lem:feller-spacings}
There is a coupling of the uniform permutation counts and independent
$Z_r\sim{\rm Pois}(1/r)$ with $\Ee|C^0_{n,r}-Z_r|\le 2/n$ for $1\le r\le n$.
\end{lemma}
\begin{proof}
Use independent bits $\xi_j$ with $\Pp(\xi_j=1)=1/j$ and count the
spacings between consecutive ones in $\xi_1,\ldots,\xi_n,1$ and in the
infinite sequence; see \cite{ArratiaTavare1992}. In the finite string
the length of the last spacing is uniform on $\{1,\ldots,n\}$, by
telescoping. Conditional on this length the remaining spacings follow the
same construction on the remaining size, as for uniform permutation
cycles successively removed at the least remaining label. For a given
$r\le n$ the artificial terminal spacing has length $r$ with probability
$1/n$. A true spacing of length $r$ ending at $j>n$ has probability
$1/[j(j-1)]$, including the two endpoints and all intervening zeros.
Their expected number is $1/n$. These are the only changes. The infinite
spacing counts have the stated joint law since the fixed-length uniform
cycle counts converge to independent Poisson variables (their joint
factorial moments of orders $a_r$ equal $\prod r^{-a_r}$ once
$n\ge\sum ra_r$), and our comparison converges in probability on each
fixed finite family.
\end{proof}

\begin{theorem}[Total variation for the integer order path]\label{thm:integer-order}
Set $L_n(j)=\lcm\{r\le j:C_{n,r}>0\}$ and define $L_n^0(j)$ analogously
for $\Pi_n$. Under exponential Ewens stability there exist $c,C>0$,
depending only on its constants, such that for $2\le m\le n$,
\[
 d_{\TV}\bigl(\cL((L_n(j))_{j=m}^n),\cL((L_n^0(j))_{j=m}^n)\bigr)
 \le C\exp(-c\sqrt{\log m}).
\]
In particular, taking $m=n$ compares the distributions of the exact
integer permutation orders at the same deck size.
\end{theorem}
\begin{proof}
For large $m$ take $b=\lfloor\sqrt{\log m}\rfloor$ and
$h=\lfloor\sqrt m\rfloor$. Couple the two long-cycle vectors by
Proposition~\ref{prop:long-cycle-tv}, and attach the entire uniform vector
and Feller spacings by conditioning on their shared marginals.
Lemma~\ref{lem:feller-spacings} bounds the probability of any discrepancy
between the uniform and Poisson counts up to $h$ by $2h/n$.
For $q\le b$, the mean number of Poisson cycles of length divisible by
$q$ in $(b,h]$ is
\[
 \frac{H_{\lfloor h/q\rfloor}-H_{\lfloor b/q\rfloor}}q
 \ge\frac{\log m}{3q}.
\]
Indeed the harmonic difference is at least
$\log((\lfloor h/q\rfloor+1)/(\lfloor b/q\rfloor+1))\ge\log(h/(2b))$.
The probability that some $q\le b$ is missed is at most
$b\exp(-\log m/(3b))$. Outside these failures all lengths at most $b$
already divide the common long-cycle LCM at cutoff $h$. For every
$j\ge m$, the LCMs therefore agree exactly. Adding the two coupling
errors $C\rho^b+2h/n$ proves the bound; increasing $C$ covers small $m$.
\end{proof}

We import the sharp classical endpoint theorem in the following form.

\begin{inputtheorem}[Barbour--Tavar\'e sharp rate
\cite{BarbourTavare1994,Zacharovas2009}]
\label{input:BT}
Let
\[
 Y_n^0=\log\ord(\Pi_n),
 \qquad
 \ell_n=\log n,
 \qquad
 a_n=\frac12\ell_n^2-\ell_n\log\ell_n,
 \qquad
 s_n=\sqrt{\ell_n^3/3}.
\]
Then
\begin{equation}\label{eq:BT}
 \Kol\!\left(\frac{Y_n^0-a_n}{s_n},N(0,1)\right)
 \le \frac{C_0}{\sqrt{\ell_n}}.
\end{equation}
\end{inputtheorem}

\begin{inputtheorem}[Zacharovas first Edgeworth expansion
\cite{Zacharovas2009}]
\label{input:Zacharovas}
Let
\[
 Y_n^0=\log\ord(\Pi_n),\qquad
 m_n^0=\Ee Y_n^0,\qquad
 \ell_n=\log n,\qquad
 s_n=\sqrt{\ell_n^3/3}.
\]
Then, for all sufficiently large $n$,
\begin{equation}\label{eq:Zacharovas}
 \sup_{x\in\R}\left|
 \Pp\left\{\frac{Y_n^0-m_n^0}{s_n}\le x\right\}
 -\Phi(x)
 -\frac{\sqrt3}{8\sqrt{\ell_n}}(1-x^2)\varphi(x)
 \right|
 \le
 C_1\left(\frac{\log\ell_n}{\ell_n}\right)^{2/3}.
\end{equation}
\end{inputtheorem}

\begin{proof}[Proofs of Theorems~\ref{thm:sharp-be} and~\ref{thm:edgeworth}]
Write $\ell=\log n$. Theorem~\ref{thm:integer-order} couples $Y_n,Y_n^0$
to agree except on an event of probability $p_n=O(\exp(-c\sqrt\ell))$.
For a common deterministic center, their distribution functions after
rescaling differ by at most $p_n$, proving the first assertion by
Input Theorem~\ref{input:BT}. To compare their exact means, bound both
logarithms by their respective sums $\sum C_{n,r}\log r$. Squaring these
sums and using the one- and two-cycle harmonic moment bounds of
Proposition~\ref{prop:harmonic-moments} gives second moments $O(\ell^4)$.
Cauchy--Schwarz on the exceptional event yields
$|\Ee Y_n-\Ee Y_n^0|=O(\ell^2\sqrt{p_n})$.
The normal distribution function and $(1-x^2)\varphi(x)$ have bounded
derivatives, so the change of center divided by $s_n$ is negligible
compared with every inverse power of $\ell$. Input
Theorem~\ref{input:Zacharovas} gives the stated expansion.
Finally $\sup_x|(1-x^2)\varphi(x)|=\varphi(0)$, by differentiation,
giving the leading Kolmogorov constant.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:det-centers}]
The preceding coupling gives $|\Ee Y_n-\Ee Y_n^0|
\le C L^2 e^{-c\sqrt L}$ for a uniform permutation $\Pi_n$, where the
constants depend only on $A,\rho$. We compute its mean through the
prime-power reduction underlying \cite[Theorem~4]{Zacharovas2009}.

For $2\le m\le n$, let $D_m$ count cycles of $\Pi_n$ with length divisible
by $m$, set $a_m=H_{\lfloor n/m\rfloor}/m$, and write $v_m=\Pp(D_m=0)$.
Then $\Ee D_m=a_m$. Deleting the multiples of $m$ in the uniform cycle
index gives the exact vacancy probability
\[
 v_m=[z^n]\frac{(1-z^m)^{1/m}}{1-z}
     =\prod_{j=1}^{\lfloor n/m\rfloor}\left(1-\frac1{jm}\right).
\]
Indeed the coefficient sums the binomial coefficients of $(1-z)^{1/m}$
through degree $\lfloor n/m\rfloor$, hence equals the corresponding
coefficient of $(1-z)^{1/m-1}$. Thus
$\Ee Y_n^0=\sum_{m\le n}\Lambda(m)(1-v_m)$ is itself an exact
deterministic center for the uniform model. Taking logarithms in the
product gives $\log v_m=-a_m+O(m^{-2})$ uniformly.
Since $\sum_{m\ge2}\Lambda(m)/m^2<\infty$, the product--LCM identity
and $\sum_{j\le n}(\log j)/j=L^2/2+O(1)$ yield
\[
 \Ee Y_n^0=\tfrac12 L^2-\sum_{2\le m\le n}\Lambda(m)G(a_m)+O(1).
\]
Here $\Ee(D_m-1)_+=a_m-1+v_m$.

The harmonic-sum estimate gives $|a_m-L/m|\le C(1+\log m)/m$ and
$0\le G'(v)\le\min(1,v)$ for $v\ge0$. Both $a_m$ and $L/m$ are
$O(L/m)$ for large $n$. Splitting at $m=L$ bounds the error in replacing
$a_m$ by $L/m$ by a constant times
\[
 \sum_{m\le L}\frac{\Lambda(m)(1+\log m)}m
 +L\sum_{m>L}\frac{\Lambda(m)(1+\log m)}{m^2}
 =O((\log L)^2)
\]
by partial summation from $\sum_{m\le x}\Lambda(m)=O(x)$.
Since $G(v)\le v^2/2$, the tail of the deterministic sum above $L^2$
is $O(L^2\sum_{m>L^2}\Lambda(m)/m^2)=O(1)$ by the same estimate.

For the elementary center, the explicit formula
\cite[Theorem~4]{Zacharovas2009} gives
\[
 \Ee Y_n^0=c(L)+
 \sum_{\zeta(\omega)=0,\ 0<\Re\omega<1}\Gamma(-\omega)L^\omega
 +O((\log L)^2),
\]
where nontrivial zeros are counted with multiplicity.
Stirling's bound and the zero count give $\sum_\omega|\Gamma(-\omega)|<\infty$.
The absence of zeros on $\Re\omega=1$ implies $L^{\Re\omega-1}\to0$
for each zero. Dominated convergence makes the sum $o(L)$ without
assuming the Riemann hypothesis.

The signed Edgeworth approximant in \eqref{eq:edgeworth} has derivative
bounded uniformly in $n$. Translating its argument from the exact mean
to $b(L)$, or to its shortened sum, costs $O_{A,\rho}((\log L)^2/s)$,
which is smaller than the error in \eqref{eq:edgeworth}.
The translation to $c(L)$ costs $o_{A,\rho}(L/s)=o_{A,\rho}(L^{-1/2})$,
as asserted.
\end{proof}

\section{The Gaussian cycle field and functional tightness}

We first record the logarithmic Riemann sums used throughout.

\begin{lemma}[Logarithmic Riemann sums]\label{lem:riemann}
If $f$ is bounded and Riemann integrable on $[0,1]$, then
\[
 \frac1{\log n}
 \sum_{r=1}^n\frac{f(\log r/\log n)}r
 \longrightarrow
 \int_0^1f(u)\,\dd u.
\]
For every fixed continuous $f$, the corresponding truncated sums up to
$n^t$ converge uniformly in $t\in[0,1]$:
\[
 \sup_{0\le t\le1}
 \left|
 \frac1{\log n}
 \sum_{r\le n^t}\frac{f(\log r/\log n)}r
 -
 \int_0^t f(u)\,\dd u
 \right|
 \longrightarrow0.
\]
\end{lemma}

\begin{proof}
Put $u_{n,r}=\log r/\log n$.  The mesh
$\max_r(u_{n,r+1}-u_{n,r})$ is $O((\log n)^{-1})$, and
\[
 u_{n,r+1}-u_{n,r}
 =
 \frac1{\log n}\log\left(1+\frac1r\right)
 =
 \frac1{r\log n}+O\left(\frac1{r^2\log n}\right).
\]
Thus the displayed sum differs by $o(1)$ from the Riemann sum associated
with the partition $(u_{n,r})$.  This proves the first assertion for
continuous functions.  Bounded Riemann-integrable functions follow by
upper and lower step-function approximation.  For continuous $f$, the
same comparison applied to every initial segment of the partition is
uniform in its endpoint, proving the second assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cycle-field}]
First replace the full sums by
\[
 \cG_n^\circ(f)
 =
 \frac1{\sqrt{\ell_n}}
 \sum_{b_n<r\le U_n}
 f(u_{n,r})\left(C_{n,r}-\frac1r\right).
\]
Proposition~\ref{prop:harmonic-moments} gives
\[
 \Ee\sum_{r\le b_n}C_{n,r}=O(\log b_n)=O(\log\log n)
\]
and
\[
 \Ee\sum_{r>U_n}C_{n,r}
 =O(\log(n/U_n)+1)=O(\log\log n).
\]
The corresponding deterministic harmonic sums have the same orders.
Hence
\[
 \cG_n(f)-\cG_n^\circ(f)\longrightarrow0
\]
in $L^1$, uniformly for $f$ in a fixed bounded set.

For fixed $f_1,\ldots,f_d$, apply
Proposition~\ref{prop:mixed-cumulant}.  The second joint cumulants satisfy
\[
 \kappa\bigl(\cG_n^\circ(f_i),\cG_n^\circ(f_j)\bigr)
 =
 \frac1{\ell_n}
 \sum_{b_n<r\le U_n}
 \frac{f_i(u_{n,r})f_j(u_{n,r})}{r}
 +o(1),
\]
which converges to $\int_0^1f_i f_j$ by
Lemma~\ref{lem:riemann}.  A joint cumulant of order $q\ge3$ is
\[
 O(\ell_n^{1-q/2})+o(1),
\]
and therefore tends to zero.  The first cumulants tend to zero, the second cumulants have the displayed
limits, and every fixed higher cumulant tends to zero.  Hence all moments
of every fixed linear combination converge to the corresponding Gaussian
moments.  Since the Gaussian law is moment-determinate, the method of
moments and Cram\'er--Wold give the asserted finite-dimensional limit.
\end{proof}

We next prove the process theorem first for the additive cycle field.
Define
\[
 B_n(t)=\sum_{r\le n^t}(\log r)C_{n,r}.
\]

\begin{proposition}[Bivariate additive functional limit]
\label{prop:additive-functional}
In $D([0,1],\R^2)$,
\[
 \left(
 \frac{K_n(t)-t\ell_n}{\sqrt{\ell_n}},
 \frac{B_n(t)-\frac12t^2\ell_n^2}{\sqrt{\ell_n^3/3}}
 \right)_{0\le t\le1}
 \Rightarrow
 \left(
 W(t),\sqrt3\int_0^t u\,\dd W(u)
 \right)_{0\le t\le1}.
\]
\end{proposition}

\begin{proof}
Write $\ell=\log n$ and take $b=\lceil\log n\rceil$.
Couple all counts above $b$ to the uniform permutation by
Proposition~\ref{prop:long-cycle-tv}, and complete both vectors using
their conditional laws. The failure probability tends to zero. For
$r\le b$, Proposition~\ref{prop:harmonic-moments} gives expected total
count $O(1+\log b)$ for either vector. Both additive coordinates, with
weights $1$ and $\sqrt3\log r/\ell$, are bounded in absolute value by a
constant per cycle before division by $\sqrt\ell$. Thus replacing the
whole vector by the uniform one changes the two paths by $o_{\mathbb P}(1)$
in supremum norm. By Lemma~\ref{lem:feller-spacings}, replacing the latter
by independent $Z_r\sim{\rm Pois}(1/r)$ costs at most $O(1/\sqrt\ell)$
in expected supremum norm.

The centered count path $X_n(t)=\ell^{-1/2}\sum_{r\le n^t}(Z_r-1/r)$
has the law of $(M(H_{\lfloor n^t\rfloor})-H_{\lfloor n^t\rfloor})/\sqrt\ell$
for a unit-rate Poisson process $M$, with $H_j=\sum_{r=1}^j1/r$.
Since $H_{\lfloor n^t\rfloor}/\ell=t+O(1/\ell)$ uniformly, the
functional central limit theorem for the Poisson process and continuity
of Brownian paths give $X_n\Rightarrow W$. Integration by parts gives
the second centered coordinate exactly as
$\sqrt3(tX_n(t)-\int_0^t X_n(v)\,dv)$, a continuous functional at every
continuous path in the Skorokhod topology. Its limit is
$\sqrt3\int_0^t u\,dW(u)$. Finally,
$\sum_{r\le n^t}(\log r)/r=\tfrac12 t^2\ell^2+O(1)$ uniformly, by
comparing the sum to its integral on the two monotonicity intervals
of $(\log x)/x$. The deterministic changes of centering vanish.
\end{proof}

\section{Proof of the functional order theorem}

\begin{proof}[Proof of Theorem~\ref{thm:general-functional}]
Proposition~\ref{prop:harmonic-moments} and
Corollary~\ref{cor:harmonic-transfer}, with $U=n$, give
\[
 \Ee\left[
 B_n(1)-\log\ord(\pi_n)
 \right]
 =
 O(\ell_n\log\ell_n).
\]
Indeed, choose $y=\ell_n^2$.  The constants in the harmonic moment bounds
are uniform over the triangular family.

By Lemma~\ref{lem:functional-transfer},
\[
 \sup_{0\le t\le1}
 \left|B_n(t)-\cO_n(t)\right|
 =
 B_n(1)-\log\ord(\pi_n).
\]
Consequently,
\[
 \sup_{0\le t\le1}
 \frac{|B_n(t)-\cO_n(t)|}{\ell_n^{3/2}}
 \longrightarrow0
\]
in $L^1$.  Apply Proposition~\ref{prop:additive-functional} and Slutsky's
theorem in $D([0,1],\R^2)$.
\end{proof}

\section{Random standardized permutations}

Let $I_n$ be a finite or countable totally ordered alphabet, and let
\[
 G_{n,1},\ldots,G_{n,m}
\]
be i.i.d.\ with probability vector
\[
 p^{(n)}=(p_{n,a})_{a\in I_n}.
\]
For a word $g=(g_1,\ldots,g_m)$, its standardization is the permutation
$\operatorname{std}(g)\in S_m$ obtained by ranking the letters increasingly,
breaking ties from left to right.  We apply the same letter distribution
$p^{(n)}$ at every auxiliary size $m$, and take the diagonal permutation
\[
 \sigma_n=\operatorname{std}(G_{n,1},\ldots,G_{n,n}).
\]

A word is primitive if it is not a nontrivial power.  Two primitive words
are conjugate if one is a cyclic rotation of the other.  Let
$\widetilde\cQ_r(I_n)$ be the set of conjugacy classes of primitive words
of length $r$.  For $\alpha\in\widetilde\cQ_r(I_n)$, put
\[
 p_\alpha=\prod_{j=1}^r p_{n,\alpha_j};
\]
this is independent of the representative.

We use the following exact result of Guerder.

\begin{inputtheorem}[Primitive-necklace cycle counts
\cite{Guerder2026}]\label{input:guerder}
For each primitive-necklace class $\alpha$, let $D_\alpha$ be the number
of cycles of $\sigma_n$ of type $\alpha$.  If
$\alpha_1,\ldots,\alpha_s$ are distinct classes, of respective lengths
$r_1,\ldots,r_s$, then for all $\ell_1,\ldots,\ell_s\ge0$,
\[
 \Pp(D_{\alpha_1}\ge\ell_1,\ldots,D_{\alpha_s}\ge\ell_s)
 =
 \begin{cases}
 \prod_{j=1}^s p_{\alpha_j}^{\ell_j},
 &\sum_jr_j\ell_j\le n,\\
 0,&\sum_jr_j\ell_j>n.
 \end{cases}
\]
Moreover,
\[
 C_{n,r}=\sum_{\alpha\in\widetilde\cQ_r(I_n)}D_\alpha.
\]
\end{inputtheorem}

\begin{proposition}[Standardized-permutation cycle index]
\label{prop:standardized-index}
For the auxiliary standardized permutations generated by $p^{(n)}$,
\[
 \cZ_n(u,\mathbf x)
 =
 \prod_{r\ge1}
 \prod_{\alpha\in\widetilde\cQ_r(I_n)}
 \frac1{1-p_\alpha x_r u^r}.
\]
Equivalently,
\[
 \cZ_n(u,\mathbf x)
 =
 \exp\left\{
 \sum_{r\ge1}\sum_{k\ge1}
 \frac{b_{n;r,k}}{rk}x_r^k u^{rk}
 \right\},
\]
where
\begin{equation}\label{eq:standardized-b}
 b_{n;r,k}
 =
 r\sum_{\alpha\in\widetilde\cQ_r(I_n)}p_\alpha^k
 =
 \sum_{w\in\cQ_r(I_n)}p_w^k.
\end{equation}
\end{proposition}

\begin{proof}
Let $N$ be independent with
\[
 \Pp(N=m)=(1-u)u^m,\qquad m\ge0.
\]
Mixing the identity in Input Theorem~\ref{input:guerder} over $N$ gives
\[
 \Pp(D_{\alpha_1}\ge\ell_1,\ldots,D_{\alpha_s}\ge\ell_s)
 =
 \prod_{j=1}^s(p_{\alpha_j}u^{r_j})^{\ell_j}.
\]
Thus, under geometric size, the $D_\alpha$ are independent geometric
variables with tails
\[
 \Pp(D_\alpha\ge\ell)=(p_\alpha u^{|\alpha|})^\ell.
\]
Their joint probability generating function is
\[
 (1-u)\cZ_n(u,\mathbf x)
 =
 \prod_\alpha
 \frac{1-p_\alpha u^{|\alpha|}}
      {1-p_\alpha x_{|\alpha|}u^{|\alpha|}}.
\]
Since the total number of letters equals
$\sum_\alpha|\alpha|D_\alpha=N$, setting all $x_r=0$ gives the weighted
Witt identity
\[
 \prod_\alpha(1-p_\alpha u^{|\alpha|})=1-u.
\]
The first displayed product follows.  Taking logarithms and using that a
primitive conjugacy class of length $r$ has exactly $r$ elements gives
\eqref{eq:standardized-b}.
\end{proof}

\begin{lemma}[M\"obius formula and exponential stability]
\label{lem:standardized-stability}
For every $r,k\ge1$,
\begin{equation}\label{eq:mobius-b}
 b_{n;r,k}
 =
 \sum_{d\mid r}\mu(d)
 \left(\sum_{a\in I_n}p_{n,a}^{kd}\right)^{r/d}.
\end{equation}
If
\[
 \sup_n\|p^{(n)}\|_\infty\le R<1,
\]
then there are $A<\infty$ and $\rho\in(0,1)$, depending only on $R$, such
that
\[
 |b_{n;r,1}-1|\le A\rho^r,
 \qquad
 |b_{n;r,k}|\le A\rho^{rk}\quad(k\ge2).
\]
\end{lemma}

\begin{proof}
Every word has a unique primitive root.  M\"obius inversion on the divisor
lattice gives \eqref{eq:mobius-b}.

Put
\[
 s_j=\sum_a p_{n,a}^j.
\]
Since $\max_ap_{n,a}\le R$,
\[
 s_j\le R^{j-1}.
\]
For $k=1$, the $d=1$ term in \eqref{eq:mobius-b} equals one.  Every term
with $d\ge2$ has absolute value at most
\[
 R^{(d-1)r/d}\le R^{r/2}.
\]
For $k\ge2$, every divisor term is bounded by
\[
 R^{(kd-1)r/d}=R^{kr-r/d}\le R^{kr/2}.
\]
There are at most $r$ divisors.  Choose any
\[
 \sqrt R<\rho<1.
\]
The polynomial divisor factor is absorbed into $A\rho^{rk}$.
\end{proof}

Combining the general theory with
Lemma~\ref{lem:standardized-stability} proves the main standardized result.

\begin{theorem}[Standardized-permutation universality]
\label{thm:standardized}
Let
\[
 \sigma_n=\operatorname{std}(G_{n,1},\ldots,G_{n,n}),
\]
where the letters are i.i.d.\ with an arbitrary finite or countable
ordered-alphabet distribution $p^{(n)}$.  Suppose
\[
 \sup_n\|p^{(n)}\|_\infty\le R<1.
\]
Then Theorems~\ref{thm:cycle-field},
\ref{thm:general-functional}, \ref{thm:sharp-be}, and~\ref{thm:edgeworth},
and Corollary~\ref{cor:endpoint-joint}, hold uniformly over all such
triangular arrays.  In particular, the constant in~\eqref{eq:sharp-be} may be chosen
to depend only on $R$.
\end{theorem}

\begin{remark}[Microscopic nonuniversality versus logarithmic universality]
For a fixed nonuniform alphabet distribution, the number of cycles of a
fixed length can converge to a sum of independent geometric variables
rather than to a Poisson variable; this is one of the phenomena identified
by Guerder \cite{Guerder2026}.  Theorem~\ref{thm:standardized} shows that
these nonclassical microscopic laws contribute only $O(1)$ to each fixed
cumulant.  On the expanding logarithmic scale, the universal $1/r$
coefficient dominates.
\end{remark}

\section{Riffle shuffles and major-index bias}

\subsection{Biased and ordinary riffle shuffles}

The inverse description of a generalized riffle shuffle assigns each card
an i.i.d.\ pile label and then sorts stably by that label; see
\cite{BayerDiaconis1992,Stanley2001}.  Depending on convention, this gives
the shuffle permutation or its inverse.  Since inversion preserves cycle
type, this distinction is immaterial here.

\begin{theorem}[One biased riffle shuffle]\label{thm:biased-riffle}
For each $n$, perform one generalized riffle shuffle with pile
probabilities $p^{(n)}=(p_{n,a})$ on a finite or countable ordered set of
piles.  If
\[
 \sup_n\max_a p_{n,a}<1,
\]
then the Gaussian cycle-field theorem, the bivariate functional
Erd\H{o}s--Tur\'an theorem, the endpoint joint law, the sharp
Berry--Esseen estimate~\eqref{eq:sharp-be}, and the Edgeworth expansion
\eqref{eq:edgeworth} all hold uniformly under the stated nonconcentration
bound.
\end{theorem}

\begin{corollary}[One ordinary $a_n$-riffle shuffle]
\label{cor:ordinary-riffle}
Let $a_n\ge2$ be arbitrary, and perform one ordinary $a_n$-riffle shuffle.
Then Theorem~\ref{thm:general-functional} holds.  Moreover, with
$\ell_n=\log n$,
\[
 \Kol\!\left(
 \frac{\log\ord(\rho_n)-\frac12\ell_n^2
       +\ell_n\log\ell_n}
      {\sqrt{\ell_n^3/3}},N(0,1)
 \right)
 \le \frac{C}{\sqrt{\ell_n}},
\]
where $C$ is uniform over all sequences $a_n\ge2$.  With exact
centering by $\Ee\log\ord(\rho_n)$, the Edgeworth expansion
\eqref{eq:edgeworth} and the exact Kolmogorov asymptotic
\eqref{eq:kol-exact} also hold uniformly.
\end{corollary}

\begin{proof}
Use the uniform alphabet distribution on $a_n$ letters.  Its largest atom
is at most $1/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:headline}]
The limit theorem is Corollary~\ref{cor:ordinary-riffle} with $a_n=2$.

The integer-order comparison follows from Theorem~\ref{thm:integer-order}.
For the total variation on the permutation group, the inverse of a one-step $2$-riffle
shuffle has at most one descent.  Let $A_n$ be this event.  Then
\[
 \Pp\{\rho_n^{-1}\in A_n\}=1.
\]
A permutation with at most one descent is determined by choosing the set
of values in its first increasing run, so there are at most $2^n$ such
permutations.  Hence
\[
 \Pp\{\Pi_n\in A_n\}\le\frac{2^n}{n!}\longrightarrow0
\]
for a uniform permutation $\Pi_n$.  Total variation is invariant under
inversion, and therefore tends to one.
\end{proof}

\subsection{Major-index-biased permutations}

For $\pi\in S_n$, write
\[
 \operatorname{maj}(\pi)
 =
 \sum_{j:\pi(j)>\pi(j+1)}j.
\]
Let $\operatorname{Maj}_{n,q}$ be the probability measure proportional to
$q^{\operatorname{maj}(\pi)}$, where $q\in(0,1)$.

\begin{lemma}[Geometric-letter representation]\label{lem:maj-representation}
Let $G_1,\ldots,G_n$ be i.i.d.\ with
\[
 \Pp(G_i=j)=(1-q)q^j,\qquad j\ge0,
\]
and put $\sigma=\operatorname{std}(G_1,\ldots,G_n)$.  If
\[
 w_0=(n,n-1,\ldots,1),
 \qquad
 \tau=w_0\sigma^{-1}w_0,
\]
then $\tau$ has law $\operatorname{Maj}_{n,q}$.  Moreover, $\tau$ and
$\sigma$ have the same cycle type.
\end{lemma}

\begin{proof}
Fix $\sigma\in S_n$, and write $i_k=\sigma^{-1}(k)$.  The event
$\operatorname{std}(G)=\sigma$ is equivalent to
\[
 G_{i_1}\le\cdots\le G_{i_n},
\]
with strict inequality between the $k$th and $(k+1)$st terms whenever
$i_k>i_{k+1}$.  Thus strict inequalities occur at the descent set of
$\sigma^{-1}$.

For a set $D\subseteq[n-1]$, the elementary partition generating function
is
\[
 \sum_{\substack{0\le a_1\le\cdots\le a_n\\
                  a_k<a_{k+1}\ \text{for }k\in D}}
 q^{a_1+\cdots+a_n}
 =
 \frac{q^{\sum_{k\in D}(n-k)}}{\prod_{j=1}^n(1-q^j)}.
\]
It follows that
\[
 \Pp\{\operatorname{std}(G)=\sigma\}
 =
 \frac{q^{\operatorname{comaj}(\sigma^{-1})}}
      {\sum_{\pi\in S_n}q^{\operatorname{comaj}(\pi^{-1})}},
\]
where
\[
 \operatorname{comaj}(\pi)
 =
 \sum_{k\in\operatorname{Des}(\pi)}(n-k).
\]
Conjugation by $w_0$ maps a descent at $k$ to a descent at $n-k$, so
\[
 \operatorname{maj}(w_0\sigma^{-1}w_0)
 =
 \operatorname{comaj}(\sigma^{-1}).
\]
The stated law follows.  Finally, inversion preserves cycle lengths and
conjugation preserves cycle type.
\end{proof}

\begin{corollary}[Major-index Erd\H{o}s--Tur\'an law]
\label{cor:maj}
Let $\pi_{n,q}$ have law $\operatorname{Maj}_{n,q}$ for a fixed
$q\in(0,1)$.  Then Theorems~\ref{thm:cycle-field},
\ref{thm:general-functional}, \ref{thm:sharp-be}, and~\ref{thm:edgeworth},
and Corollary~\ref{cor:endpoint-joint}, hold.  The conclusions, including the
constant in the sharp Berry--Esseen estimate, are uniform for triangular
parameters $q_n\ge q_0>0$.
\end{corollary}

\begin{proof}
The largest atom of the geometric distribution is $1-q$.  Apply
Theorem~\ref{thm:standardized} and
Lemma~\ref{lem:maj-representation}.
\end{proof}

\section{Asymmetric shelf shuffles}

We now turn to a model not generated by ordinary standardization.

An $(m,p)$-shelf shuffle has $m$ labeled shelves.  Cards are dealt
sequentially from the bottom, assigned independently and uniformly to a
shelf, and placed at the top of that shelf with probability $p$ and at the
bottom with probability $q=1-p$.  The shelf piles are then concatenated in
shelf order.  Let $\nu_{n,m}^{(p)}$ be the induced law on $S_n$.

Tripathi proved the following exact cycle-index formula.

\begin{inputtheorem}[Tripathi's shelf-shuffle cycle index
\cite{Tripathi2026}]\label{input:tripathi}
For fixed $m\ge1$ and $p\in(0,1)$,
\[
 1+\sum_{n\ge1}u^n
 \sum_{\pi\in S_n}\nu_{n,m}^{(p)}(\pi)
 \prod_{i\ge1}x_i^{C_i(\pi)}
 =
 \exp\left\{
 \sum_{i\ge1}\sum_{r\ge1}
 \frac{B_{i,r}^{(m,p)}}{ir}x_i^ru^{ir}
 \right\},
\]
where
\begin{equation}\label{eq:tripathi-B}
 B_{i,r}^{(m,p)}
 =
 \sum_{d\mid i}
 \mu(d)m^{i/d-ir}
 \bigl(p^{dr}-(-q)^{dr}\bigr)^{i/d}.
\end{equation}
At $\mathbf x=\mathbf1$, the generating function equals $(1-u)^{-1}$.
\end{inputtheorem}

\begin{lemma}[Uniform exponential stability for shelf shuffles]
\label{lem:shelf-stability}
Fix $\eps\in(0,1/2]$.  There are $A_\eps<\infty$ and
$\rho_\eps\in(0,1)$ such that, for all
\[
 m=1,\ \eps\le p\le1-\eps,\qquad\text{or}\qquad m\ge2,\ 0\le p\le1,
\]
the coefficients in \eqref{eq:tripathi-B} satisfy
\[
 |B_{i,1}^{(m,p)}-1|\le A_\eps\rho_\eps^i,
\]
and
\[
 |B_{i,r}^{(m,p)}|\le A_\eps\rho_\eps^{ir},
 \qquad r\ge2.
\]
\end{lemma}

\begin{proof}
Put $q=1-p$ and
\[
 \alpha(p)=\sqrt{p^2+q^2}.
\]
Uniformly for $p\in[\eps,1-\eps]$,
\[
 \alpha(p)\le
 \alpha_\eps:=\sqrt{1-2\eps(1-\eps)}<1.
\]
For every integer $s\ge2$, monotonicity of $\ell^r$ norms gives
\[
 p^s+q^s\le\alpha(p)^s.
\]

When $r=1$ and $d=1$, the summand in
\eqref{eq:tripathi-B} is
\[
 (p+q)^i=1.
\]
For $r=1$ and $d\ge2$,
\[
 \left|
 m^{i/d-i}\bigl(p^d-(-q)^d\bigr)^{i/d}
 \right|
 \le\alpha_\eps^i.
\]
For $r\ge2$ and every $d\mid i$,
\[
 \left|
 m^{i/d-ir}\bigl(p^{dr}-(-q)^{dr}\bigr)^{i/d}
 \right|
 \le\alpha_\eps^{ir},
\]
because $m^{1-dr}\le1$. For $m\ge2$ and arbitrary $0\le p\le1$,
the factor $m^{i/d-ir}$ alone is at most $2^{-ir/2}$ whenever $dr\ge2$,
and $|p^{dr}-(-q)^{dr}|\le1$. The cycle index extends to both endpoints
by polynomial continuity at each fixed deck size. Since
$\alpha_\eps\ge 2^{-1/2}$, the same estimates apply. There are at most
$i$ divisors. Choose
$\rho_\eps\in(\alpha_\eps,1)$ and absorb the divisor factor into
$A_\eps\rho_\eps^{ir}$.
\end{proof}

\begin{theorem}[One asymmetric shelf shuffle]
\label{thm:shelf}
Let
\[
 m_n\ge1,
 \qquad
 (m_n=1\ \Longrightarrow\ \eps\le p_n\le1-\eps),\qquad 0\le p_n\le1,
\]
and let $\pi_n$ have law $\nu_{n,m_n}^{(p_n)}$.  Then the Gaussian
cycle-field theorem, the bivariate functional Erd\H{o}s--Tur\'an theorem,
the endpoint joint law, the sharp Berry--Esseen theorem, and the universal
first Edgeworth expansion hold uniformly
over these parameters.  In particular, with $\ell_n=\log n$,
\[
 \Kol\!\left(
 \frac{\log\ord(\pi_n)-\frac12\ell_n^2
       +\ell_n\log\ell_n}
      {\sqrt{\ell_n^3/3}},N(0,1)
 \right)
 \le \frac{C_\eps}{\sqrt{\ell_n}}.
\]
\end{theorem}

\begin{proof}
For each target $n$, use the cycle-index family with the same parameters
$(m_n,p_n)$ at every auxiliary size.  Input
Theorem~\ref{input:tripathi} and
Lemma~\ref{lem:shelf-stability} verify exponential Ewens stability.
Apply Theorems~\ref{thm:cycle-field},
\ref{thm:general-functional}, \ref{thm:sharp-be}, and~\ref{thm:edgeworth}.
\end{proof}

\begin{remark}
The theorem is uniform in the number of shelves.  It includes a single
shelf, a fixed number of shelves, and an arbitrarily growing number of
shelves.  The parameter restriction excludes only degeneration toward
always placing at the top or always placing at the bottom.
\end{remark}

\section{Boundary of the universality class}

The nonconcentration conditions cannot simply be removed.

For standardized permutations, take a two-letter alphabet with
\[
 p_{n,0}=1-\delta_n,\qquad p_{n,1}=\delta_n,
\]
where $n\delta_n\to0$.  With probability tending to one, every letter is
zero, so the standardized permutation is the identity and its order is
one.  Thus $\|p^{(n)}\|_\infty\to1$ can destroy the Erd\H{o}s--Tur\'an
law completely.

For shelf shuffles, the endpoint parameters can also destroy the
conclusion.  When $m=1$, the rules $p=0$ and $p=1$ produce, respectively,
the identity and the reversal permutation (up to the harmless convention
for reading the deck); their orders are bounded by two.  Thus the theorem
identifies a genuine uniform nondegeneracy regime.  It does not assert
universality throughout every possible boundary scaling.

A natural next question is to classify the transition when the exponential
stability parameter $\rho=\rho_n$ tends to one.  In the standardized model
this means that one letter becomes dominant.  In the single-shelf model it means
$p_n$ approaches zero or one.  Such regimes may exhibit different order
scales and are not addressed here.

\section{Consequences and further directions}

The results establish a reusable principle:

\begin{quote}
An exponentially localized perturbation of the Ewens cycle index may
change every fixed short-cycle law while leaving the entire logarithmic
Gaussian cycle field, and hence the Erd\H{o}s--Tur\'an order process,
unchanged.
\end{quote}

The theorem applies with no convergence of the underlying parameter
profile.  It is therefore robust under triangular arrays of biased riffle
probabilities, alphabet sizes, shelf numbers, and shelf asymmetries within
the stated compact regime.

The scalar order-level problem is settled through the first Edgeworth term:
the sharp rate, its optimality, and the universal leading Kolmogorov
constant are all identified.  The long-cycle total-variation theorem also
suggests quantitative finite-dimensional extensions, but a sharp
multivariate or path-space Berry--Esseen theorem requires a choice of metric
and a separate Gaussian approximation argument; it is not claimed here.
A second direction is to weaken exponential stability to polynomial or
operator-theoretic mixing of the cycle-index coefficients.  That extension
would be relevant to dense kernel/permanental permutations and weak
Mallows permutations.

\appendix

\section{A coefficient-tail lemma}

We record the elementary estimate used in
Proposition~\ref{prop:mixed-cumulant}.

\begin{lemma}\label{lem:coefficient-tail}
Let $q$ be fixed.  Suppose
\[
 A_j(u)=\sum_{r\le U}a_{j,r}u^r,
 \qquad
 \sum_r|a_{j,r}|\le M\log n,
\]
and let
\[
 E_j(u)=\sum_{m\ge b}e_{j,m}u^m,
 \qquad
 \sum_{m\ge b}|e_{j,m}|\le M\rho^b
\]
for $1\le j\le q$, where $\rho<1$.  If $qU<n$, then the difference between
the sum of coefficients through degree $n$ and the value at $u=1$ of any
product of at most $q$ factors selected from the $A_j+E_j$ is
\[
 O_{q,M}\bigl((1+\log n)^q\rho^b\bigr).
\]
\end{lemma}

\begin{proof}
The product containing only $A$ factors has degree at most $qU<n$ and
therefore contributes no tail.  Every other product contains an $E$
factor.  Bound its total absolute coefficient mass by the product of the
$\ell^1$ coefficient norms.
\end{proof}

\paragraph{Acknowledgment of AI assistance.}
GPT and Claude were used during manuscript development. Codex assisted with
the proof and literature audit, the Feller coupling and exact integer-order
comparison, the shelf endpoint extension, the deterministic centering calculation, and manuscript revision.

\end{document}